\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\G}{\mathcal G}
\newcommand{\cut}{\square}
\newcommand{\dc}{\delta_{\cut}}
\newcommand{\norm}[1]{\lVert #1\rVert_{\cut}}
\newcommand{\RN}{\operatorname{RN}}
\newcommand{\Forb}{\operatorname{FORB}}
\newcommand{\E}{\mathbb E}
\newcommand{\law}{P_n^W}
\newcommand{\ent}[2]{d(#1\mid #2)}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\DeclareMathOperator{\dist}{dist}
\title{Quadratic large deviations for graphon sampling}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every graphon $W$, we prove a large deviation
principle at speed $n^2$ for $G(n,W)$ in the cut metric, with both the
vertex locations and the edges random. This answers the quadratic-speed
question of Grebík and Pikhurko. We obtain the rate by optimizing the
integrated Bernoulli relative entropy over changes of the vertex law
and taking the lower semicontinuous envelope. The main step realizes a finite matrix
of conditional edge probabilities on small neighbourhoods of sampled
points, preserving the entropy bound even where $W$ takes the values zero
and one. We characterize the speed sequences for which a large deviation
principle holds. A uniform upper bound in $W$ gives a quadratic
large deviation principle for the finite restrictions of every exchangeable
infinite simple graph.
\end{abstract}

\section{Introduction}

Let $W\colon[0,1]^2\to[0,1]$ be symmetric and Lebesgue measurable.
Choose $X_1,\ldots,X_n$ independently with the uniform distribution
$\lambda$ on $[0,1]$. Given these points, join each pair $i<j$
independently with probability $W(X_i,X_j)$. Write $G(n,W)$ for the
resulting simple graph. How likely is it that the graph resembles a
prescribed graphon $V$ in cut distance?

There are $n$ independent vertex choices and $\binom n2$ conditionally
independent edge choices. The two corresponding scales can already be
seen in the probability that the sample is complete. If $W=p\in(0,1)$ everywhere,
this probability is $p^{\binom n2}$. Change $W$ to one on $B\times B$,
where $\lambda(B)=a>0$, leaving it unchanged elsewhere. The probability of a complete
graph is now at least $a^n$. Thus a modification of arbitrarily
small area can erase the entire quadratic cost. In particular,
approximation of $W$ in $L^1(\lambda^2)$ gives little control of this cost.

Chatterjee and Varadhan \cite{CV} established the quadratic large
deviation principle for constant $W$. Borgs, Chayes, Gaudio, Petti and
Sen \cite{BCGPS} treated stochastic block models with prescribed block
sizes. Grebík and Pikhurko \cite[Theorems 1.3 and 1.4]{GP} proved the
linear-speed principle for every $W$ and the quadratic-speed principle
for every finite step graphon. In the latter result the block sizes are
random. Their proof reduces to prescribed sizes by optimizing over a
finite-dimensional simplex of type proportions. For general $W$ they also identified
the rates between the two scales and above the quadratic scale. They
singled out the general quadratic case in \cite[Section 11]{GP}.

Another special case follows from the random-type model of Braunsteins,
den Hollander and Mandjes \cite[Theorem 2.6(ii) of the preprint]{BHM}.
For continuous $W$ bounded away from zero and one, take their edge
function $H(x,y,F)=W(x,y)$. Their reference graphon then varies
continuously in $L^1$ under weak convergence of type laws, by almost
everywhere convergence of the quantile functions. For i.i.d.\
uniform types the empirical law has rate identically zero at speed
$\binom n2$. Indeed, in any nonempty weakly open set one can choose
a finite atomic law. Assigning points to small intervals around its atoms
in proportions rounded to multiples of $1/n$ has probability at least $\exp(-O(n))$.
With both speeds equal to $\binom n2$, their theorem therefore gives
the quadratic principle in this case. Our argument dispenses with both
continuity and separation from the endpoints.

The distinction between random vertex locations and prescribed edge
parameters matters here. In Markering's inhomogeneous model \cite{M}
the edge parameters form a deterministic array, with integrability
conditions on the logarithms of the reference probabilities and their
complements. Dupuis and Medvedev \cite{DM} use cell averages of a
measurable kernel on a fixed grid. In the weighted setting of Dionigi
and Zucal \cite{DZ}, edge weights are independent with a common
reference law. In $G(n,W)$ two edges meeting at a vertex share a random
input even when $W$ is fixed.

\subsection{The rate and the main result}

We use the compact metric space $(\G,\dc)$ of graphons modulo cut
distance zero. For a bounded kernel $K$ put
\[
 \norm K=\sup_{S,T}\left|\int_{S\times T}K\,d\lambda^2\right|,
 \qquad
 \dc(U,V)=\inf_{\phi,\psi}\norm{U^\phi-V^\psi},
\]
where $S,T$ are measurable, $\phi,\psi$ preserve Lebesgue measure and
$U^\phi(x,y)=U(\phi(x),\phi(y))$. We use compactness in the one-colour
case of \cite[Theorem 7.1]{GP}. We identify a matrix with its step
kernel on equal intervals and a graph with its adjacency matrix.
Brackets denote passage to $\G$. Write $\law$ for the law of $[G(n,W)]$.

For a probability measure $\nu\ll\lambda$, write $[Q,\nu]$ for the
class of the graphon $Q$ on $([0,1],\nu)$. Equivalently, pull $Q$ back
by a map taking $\lambda$ to $\nu$, as in \cite[(1.7)]{GP}. The class
is independent of the map. We may always take Borel versions of the
kernels since all vertex measures used here are absolutely continuous.

For $q,p\in[0,1]$ put
\[
 \ent qp=q\log\frac qp+(1-q)\log\frac{1-q}{1-p},
\]
using natural logarithms. A term with zero numerator is zero, and a
positive numerator over zero gives infinity. For a graphon $Q$ and a
probability measure $\nu$ with bounded density relative to $\lambda$, set
\begin{equation}\label{cost}
 J_W(Q,\nu)=\frac12\int_{[0,1]^2}
 \ent{Q(x,y)}{W(x,y)}\,d\nu(x)\,d\nu(y).
\end{equation}
The density bound may depend on $\nu$. Define
\begin{equation}\label{rate}
 I_W(V)=\sup_{r>0}\inf\bigl\{J_W(Q,\nu):\dc([Q,\nu],V)<r\bigr\}.
\end{equation}
The infimum runs over the pairs just described, with $\inf\varnothing=\infty$.

\begin{theorem}\label{main}
For every graphon $W$, the laws $\law$ satisfy a large deviation
principle on $\G$ at speed $n^2$ with good rate function $I_W$.
For every open $O$ and every closed $F$ in $\G$,
\[
 \liminf_{n\to\infty}\frac{\log\law(O)}{n^2}\ge -\inf_O I_W,
 \qquad
 \limsup_{n\to\infty}\frac{\log\law(F)}{n^2}\le -\inf_F I_W .
\]
\end{theorem}

For constant $W=p$, the integral in \eqref{cost} depends only on the
output $[Q,\nu]$ and equals the Chatterjee--Varadhan cost. For step
graphons, the rate agrees by uniqueness with \cite[Theorem 1.4]{GP}.
In general, \eqref{rate} allows the vertex law to depend on the
accuracy required. Section~\ref{sec:speeds} identifies both the zero
set and the closure of the finite-rate set, and gives a criterion for
arbitrary speed sequences. Section~\ref{sec:mix} treats exchangeable
graphs.

\subsection{Strategy}

For the lower bound one fixes $(Q,\nu)$ and changes the sampling law.
The vertex entropy grows only linearly. The difficulty in the upper
bound is that a favourable choice of vertex locations at size $n$ could
lie in regions of mass tending to zero arbitrarily fast.

We use the regularity and convex covering approach to large deviations
as in Cook and Dembo \cite{CD} and Cook, Dembo and Pham \cite{CDP}.
At fixed cut accuracy we partition the labelled graphs into
$\exp(O(n))$ classes. Inside one class and at one fixed list of vertex
locations, conditioning on the event gives a matrix of edge means close
to every graph in that part of the event. The product law bounds the relative entropy of that matrix.

Grebík and Pikhurko \cite[Section 6, Step (II)]{GP} use disjoint
intervals around a density point to show that a finite graph of positive
induced density admits approximate blow-ups with probability at least
$\exp(-O(n^2))$. They allow errors on exceptional pairs and within parts.
The key step here is to extend this construction to the matrix of
conditional edge means while retaining its individual entropy costs.
We give each sampled point a small interval of mass $1/n$ under a new
vertex law. On the off-diagonal rectangles, Lebesgue differentiation
lets us prescribe the desired edge means except on small sets. There
we keep $W$ itself, since even a tiny set can carry infinite entropy.
This gives an admissible pair in \eqref{rate} for use in the upper bound.
The interval lengths never enter the bound, which is uniform over $W$.

\section{The lower bound}\label{sec:lower}

By monotonicity the supremum in \eqref{rate} is the limit as $r\downarrow0$. If $I_W(V)>t$,
then the infimum defining it exceeds $t$ for some radius $r$.
Every point of $B(V,r/2)$ has its $r/2$-ball in $B(V,r)$, so $I_W$
is lower semicontinuous and, by compactness, good. For open $O$,
\begin{equation}\label{open}
 \inf_O I_W=\inf\{J_W(Q,\nu):[Q,\nu]\in O\}.
\end{equation}
Indeed $I_W([Q,\nu])\le J_W(Q,\nu)$, and every $V\in O$ has a ball
contained in $O$.

We recall the sampling fact needed below. For i.i.d.\ points of law
$\nu$ and conditionally independent edges of kernel $Q$, the empirical
graphon converges in probability to $[Q,\nu]$ in cut distance.
To see this, first replace the adjacency matrix by its matrix of
conditional means, with zero diagonal. The cut norm of a matrix is
the largest absolute rectangular sum divided by $n^2$, since the
fractions of intervals used in each coordinate can be optimized at
endpoints. For any fixed $\epsilon>0$, Hoeffding's inequality
conditionally on the points bounds the probability of an error exceeding
$\epsilon n^2$ on a given rectangle by $2\exp(-c\epsilon^2 n^2)$
for an absolute $c>0$. Each independent unordered edge has coefficient
at most two. A union bound over at most $4^n$ rectangles suffices.

Next approximate $Q$ in $L^1(\nu^2)$ by a symmetric finite step
graphon $S$, using conditional expectations on refining interval
partitions. The expected normalized absolute difference between the
two off-diagonal sampled matrices is at most $\|Q-S\|_{L^1(\nu^2)}$.
For $S$ the empirical part proportions converge almost surely to their
masses. Matching each part up to its common mass gives convergence in
cut distance, since the unmatched rows and columns have vanishing
mass and the diagonal costs at most $1/n$. The assertion follows by
Markov's inequality and then arbitrarily accurate approximation.

Fix $[Q,\nu]\in O$ with finite $J_W(Q,\nu)$. Let $R_n$ be the joint
law of the points and the labelled graph under $(Q,\nu)$, and $P_n$
the original joint law. The chain rule for relative entropy gives
\begin{equation}\label{chain}
 D(R_n\Vert P_n)=nD(\nu\Vert\lambda)+n(n-1)J_W(Q,\nu).
\end{equation}
Indeed, conditional on the points, the entropies add over unordered
pairs. The vertex divergence is finite since the density is bounded.
If $a_n$ denotes the probability of $O$ under the new sampling law,
then $a_n\to1$. Projecting onto the indicator of this event gives
\[
 D(R_n\Vert P_n)\ge\ent{a_n}{\law(O)}
       \ge -\log 2-a_n\log\law(O).
\]
Divide by $n^2$, use \eqref{chain}, and optimize by \eqref{open}.
This proves the open-set bound.

\section{Realizing a finite matrix}\label{sec:lift}

Fix a symmetric Borel version of $W$. Call a list $x_1,\dots,x_n$
regular if its entries are distinct interior points and every
$(x_i,x_j)$ with $i\ne j$ is a Lebesgue point of $W$ with value
$W(x_i,x_j)$. Almost every list is regular by the planar Lebesgue
differentiation theorem applied to each pair. The diagonal points
$(x_i,x_i)$ play no role.

\begin{lemma}\label{lift}
Let $x_1,\ldots,x_n$ be regular and put $p_{ij}=W(x_i,x_j)$ for
$i\ne j$. Let $q$ be a symmetric $[0,1]$-valued matrix with zero
diagonal such that
\[
 L=\frac1{n^2}\sum_{i<j}\ent{q_{ij}}{p_{ij}}<\infty.
\]
For every $\eta>0$ there is a pair $(Q,\nu)$ admissible in
\eqref{rate} with
\[
 \dc([Q,\nu],[q])\le \eta+1/n,\qquad J_W(Q,\nu)\le L+\eta.
\]
\end{lemma}

\begin{proof}
Take disjoint intervals $B_i$ of common length $h$ centred at $x_i$
inside $[0,1]$, and let $\nu$ be uniform on their union. The density
is bounded by $1/(nh)$ and $\nu(B_i)=1/n$. Keep $Q=W$ on each
$B_i\times B_i$ and outside the square of the union. The diagonal
blocks have total $\nu^2$-mass $1/n$ and cost zero.

For each $i<j$ we specify $Q$ on $B_i\times B_j$ and reflect the
choice across the diagonal. If $p_{ij}\in\{0,1\}$, finiteness forces
$q_{ij}=p_{ij}$. Set $Q=W$ there. The average of $|Q-q_{ij}|$ on
this rectangle tends to zero as $h\downarrow0$.

For $0<p_{ij}<1$, continuity at $p_{ij}$ gives a $t_{ij}>0$ such
that whenever $|p'-p_{ij}|<t_{ij}$ we have $0<p'<1$ and
\[
 \ent{q_{ij}}{p'}\le \ent{q_{ij}}{p_{ij}}+\eta .
\]
This holds also for $q_{ij}=0,1$. On the rectangle put
\[
 Q(x,y)=
 \begin{cases}
 q_{ij}, & |W(x,y)-p_{ij}|<t_{ij},\\
 W(x,y), & \text{otherwise}.
 \end{cases}
\]
By the Lebesgue point property the second case occupies a vanishing
fraction of the rectangle. On this exceptional set the cost is zero,
even if $W$ takes an endpoint value there. The average of
$|Q-q_{ij}|$ again tends to zero.

There are only finitely many rectangles. Choose $h$ so that the
total off-diagonal $L^1(\nu^2)$ error is at most $\eta$.
Mapping the $i$th standard interval linearly onto $B_i$ gives the
distance estimate. Each ordered rectangle has mass $1/n^2$, so the
factor $1/2$ in \eqref{cost} yields the claimed bound on $J_W$.
\end{proof}

\section{A uniform upper bound}\label{sec:upper}

The next covering is the usual weak regularity argument of Frieze
and Kannan \cite{FK}. We keep the vertex labels throughout the
covering so that we can take conditional expectations in a normed space.

\begin{lemma}\label{cover}
For each $\eta>0$ the simple graphs on $[n]$ can be partitioned into
at most $\exp(C_\eta n)$ classes of diameter at most $\eta$ in cut
norm, with $C_\eta$ independent of $n$.
\end{lemma}

\begin{proof}
Set $\epsilon=\eta/4$. For an adjacency matrix $A$, start with
the one-part partition $\mathcal P$ of $[n]$ and let $A_{\mathcal P}$
be the matrix of block averages. If
$\norm{A-A_{\mathcal P}}>\epsilon$, refine each part by membership
in the two sets witnessing this inequality. There are at most four
times as many parts. The indicator of the witnessing rectangle is
measurable for the new block partition, so the difference of the two
block averages has normalized $L^2$ norm greater than $\epsilon$.
Orthogonality increases the squared norm of the block average by more
than $\epsilon^2$, and this squared norm is at most one.

Thus $K=4^{\lceil\epsilon^{-2}\rceil}$ parts suffice. Round the final
block values to a grid of size $M=M_\epsilon$ with error at most
$\epsilon$. Choose one description per graph. There are at most
$K^n M^{K^2}$ descriptions, and each graph is within $2\epsilon$ in
cut norm of its description.
\end{proof}

Write $A^{+r}=\{V:\dist(V,A)<r\}$ in $\G$.

\begin{proposition}\label{uniform}
For every graphon $W$, Borel set $A\subseteq\G$, $\eta>0$ and
$n>1/\eta$,
\begin{equation}\label{upper}
 \frac1{n^2}\log\law(A)
 \le -\inf_{A^{+3\eta}} I_W+\eta+\frac{C_\eta}{n}
             +\frac{\log 2}{n^2}.
\end{equation}
\end{proposition}

\begin{proof}
Suppose $a=\law(A)>0$. Intersect the event with one class from
Lemma~\ref{cover} to obtain a set $E$ of labelled graphs of
probability at least $a\exp(-C_\eta n)$. Write $P_x$ for the
conditional edge law given the list $x$ of vertex locations.
Averaging over $x$ and using the full measure of regular lists,
choose a regular $x$ with
\[
 b=P_x(E)\ge \tfrac12 a\exp(-C_\eta n).
\]
Let $R=P_x(\,\cdot\mid E)$ and let $q$ be the mean adjacency matrix
under $R$. For any $H\in E$, convexity of the labelled cut norm gives
\[
 \norm{q-H}\le \E_R\norm{G-H}\le\eta ,
\]
where $G$ denotes the random adjacency matrix. This is where the
common labelling matters.

The law $P_x$ is a product with parameters $p_{ij}=W(x_i,x_j)$.
Let $R^\otimes$ be the product of the one-edge marginals of $R$.
Splitting the logarithm of the likelihood ratio gives
\[
 -\log b=D(R\Vert P_x)
 =D(R\Vert R^\otimes)+\sum_{i<j}\ent{q_{ij}}{p_{ij}} .
\]
All identities hold on the support of $R$, including when some
coordinates of $P_x$ are deterministic. Applying Lemma~\ref{lift}
now gives an output within $2\eta+1/n<3\eta$ of $[H]\in A$ with cost
at most $-n^{-2}\log b+\eta$. This bounds $\inf_{A^{+3\eta}}I_W$
from above and proves \eqref{upper}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For closed $F$, compactness and lower semicontinuity give
$\inf_{F^{+3\eta}} I_W\uparrow\inf_F I_W$ as $\eta\downarrow0$.
Indeed, if the limit is finite, a convergent subsequence of approximate
minimizers has limit in $F$ with rate no larger than that limit of
infima. Take the upper limit in $n$ in \eqref{upper} and then send
$\eta$ to zero. The lower bound was proved in Section~\ref{sec:lower}.
\end{proof}

\section{The two boundary sets and the choice of speed}\label{sec:speeds}

We use the notation of \cite[Section 1.4]{GP}. Let $\RN(W)$ be the
cut closure of the classes $[W,\nu]$ for all $\nu\ll\lambda$. Let
$\Forb(W)$ consist of those $V$ for which every finite labelled
graph of positive induced density in $V$ also has positive induced
density in $W$. Here $t_{\rm ind}(H,W)$ is the probability of obtaining
exactly $H$ in the labelled sample of its order. These densities are
continuous on $\G$ by the counting lemma, or directly by telescoping
the product of edge and nonedge factors. With the other variables
fixed, the factors multiplying a single difference split into a
constant and two one-variable functions in $[0,1]$, so integration
of their level sets bounds each term by the cut norm.

Grebík and Pikhurko \cite[Section 11]{GP} observed that every candidate
quadratic rate must vanish on $\RN(W)$. The formula and the uniform
bound identify both boundary sets exactly.

\begin{proposition}\label{ends}
For every $W$,
\[
 \{I_W=0\}=\RN(W),\qquad
 \overline{\{I_W<\infty\}}=\Forb(W).
\]
\end{proposition}
\begin{proof}
Taking $Q=W$ gives zero cost for every bounded density.
Truncation and normalization approximate any $\nu\ll\lambda$ in total
variation. Couple the two vertex laws with mismatch probability equal
to their total variation distance and pull the kernels back to this
common space. The $L^1$ error is at most twice that probability.
Thus $I_W$ vanishes on $\RN(W)$. Conversely, the binary Pinsker
inequality $\ent qp\ge 2(q-p)^2$ and Cauchy--Schwarz give
\[
 \dc([Q,\nu],[W,\nu])\le \sqrt{J_W(Q,\nu)} .
\]
Apply \eqref{rate} to obtain the first identity.

If $J_W(Q,\nu)<\infty$, the law of every finite sample under
$(Q,\nu)$ is absolutely continuous with respect to the original
sample law by \eqref{chain}. Thus $[Q,\nu]\in\Forb(W)$, a closed
set. By \eqref{rate} this also holds for every finite-rate point.
Conversely, for $V\in\Forb(W)$ and an open neighbourhood $O$ of $V$,
sampling from $V$ hits $O$ with positive probability for all sufficiently
large $n$. At least one labelled graph witnessing this has positive
probability under $W$. Given $r>0$, take $O=B(V,r/2)$ and $3\eta<r/2$.
For large $n$, \eqref{upper} forces $\inf_{O^{+3\eta}}I_W<\infty$.
This proves the reverse inclusion.
\end{proof}

Grebík and Pikhurko \cite[Section 11]{GP} settled all speeds when
$\RN(W)=\Forb(W)$ and described the subsequence argument for
nonexistence, including the subquadratic case. When the sets differ,
Proposition~\ref{ends} supplies a point of strictly positive finite
quadratic rate. This distinguishes different quadratic normalizations
in the same argument.

\begin{corollary}\label{speeds}
Let $s(n)>0$ tend to infinity. The laws $\law$ satisfy a large
deviation principle at speed $s(n)$ if and only if both of the following
conditions hold, with limits allowed in $[0,\infty]$.
\begin{enumerate}
\item If $W$ is not almost everywhere constant, then $s(n)/n$ converges.
\item If $\RN(W)\ne\Forb(W)$, then $s(n)/n^2$ converges.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $\chi_S$ for zero on $S$ and infinity elsewhere, and $K_W$
for the linear rate in \cite[(1.8)]{GP}. On any subsequence on which
both ratios converge, the rates are as follows, with $0<c<\infty$.
\[
\begin{array}{c|c|c}
 \lim s(n)/n & \lim s(n)/n^2 & \text{rate}\\ \hline
 0&0&\chi_{\{[W]\}}\\
 c&0&K_W/c\\
 \infty&0&\chi_{\RN(W)}\\
 \infty&c&I_W/c\\
 \infty&\infty&\chi_{\Forb(W)}
\end{array}
\]
The fourth row follows from Theorem~\ref{main} by rescaling. The
others are \cite[Theorem 1.3]{GP}. To apply a full-sequence result
along a subsequence, fill the remaining indices with a speed in the
same row.

If an LDP holds on the full sequence, all such subsequences have the same rate by uniqueness.
Conversely, agreement suffices, since every subsequence has a further
one on which both ratios converge. Applying this observation to a
subsequence witnessing failure of either large deviation bound gives
a contradiction.

For nonconstant $W$, \cite[Proposition 3.1]{GP} gives a point in
$\RN(W)$ with strictly positive finite $K_W$. There the first three
rows give respectively infinity, $K_W/c$ and zero, and the last two
also give zero. This forces the first condition. If the two sets
differ, Proposition~\ref{ends} gives a point of $\Forb(W)$ outside
$\RN(W)$ with strictly positive finite $I_W$. There the first three
rows give infinity, the fourth gives $I_W/c$ and the fifth gives
zero. This forces the second condition. Finally, for constant $W$
the first three rows coincide, and for $\RN(W)=\Forb(W)$ the last
three coincide by Proposition~\ref{ends}. Under the two stated
conditions all possible subsequential rates therefore agree.
\end{proof}

\section{Exchangeable infinite graphs}\label{sec:mix}

Let $G$ be an infinite random simple graph on the positive integers
whose law is invariant under finite permutations. By the exchangeable
graph representation \cite[Sections 5 and 6]{DJ}, there is a probability
measure $\pi$ on $\G$ such that the law of the restriction to $[n]$,
viewed in $\G$, is
\[
 P_n^\pi=\int \law\,d\pi([W]).
\]
For finite $n$ these probabilities depend continuously on $[W]$,
being finite sums of induced densities. The same mixing measure works
for every $n$.

For open $O\subseteq\G$ put
\[
 m_W(O)=\inf_O I_W,\qquad
 m(O)=\essinf_{[W]\sim\pi} m_W(O).
\]
To verify measurability and independence of representatives, exhaust
$O$ by increasing closed sets $K_j\subseteq O$ whose interiors cover
$O$, for example by imposing distance at least $1/j$ from the complement.
For $O=\G$ take $K_j=\G$. Theorem~\ref{main} gives
\[
 m_W(O)=\inf_j\liminf_{n\to\infty}
             \left(-\frac1{n^2}\log\law(K_j)\right).
\]
Indeed each inner lower limit lies between $\inf_{K_j}I_W$ and
$\inf_{\operatorname{int} K_j} I_W$. This formula also recovers $I_W$
itself by taking shrinking open balls.

\begin{theorem}\label{mixture}
The laws $P_n^\pi$ satisfy a large deviation principle at speed $n^2$
with good rate function
\[
 I_\pi(V)=\lim_{r\downarrow0}m(B(V,r)).
\]
\end{theorem}

\begin{proof}
As for \eqref{rate}, $I_\pi$ is lower semicontinuous. For every open
$O$ we have $\inf_O I_\pi=m(O)$. The left side is at least the right
side by monotonicity. For $t<\inf_O I_\pi$, cover $O$ by balls inside
$O$ with $m$ greater than $t$. Take a countable subcover, using second
countability. The value of $m$ on a countable union of open sets is
the infimum of their values, since countably many exceptional null
sets have null union. Thus $m(O)\ge t$.

For closed $F$, integrate the exponential form of \eqref{upper}.
The errors are independent of $W$, giving
\[
 \frac1{n^2}\log P_n^\pi(F)
 \le -m(F^{+3\eta})+\eta+\frac{C_\eta}{n}+\frac{\log2}{n^2}.
\]
Use the open-set identity just proved, let $n\to\infty$, then
$\eta\downarrow0$, and apply compactness as in Section~\ref{sec:upper}.

For open $O$ with $m(O)<\infty$, take $t>m(O)$. A set of positive
$\pi$-measure satisfies $m_W(O)<t$. On this set the open-set bound
of Theorem~\ref{main} yields $e^{tn^2}\law(O)\to\infty$. Fatou's
lemma gives $e^{tn^2}P_n^\pi(O)\to\infty$. Let $t\downarrow m(O)$.
When $m(O)=\infty$ the lower bound is automatic.
\end{proof}

\end{document}